\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Minimal k-Prolific Permutations for Every Odd k: Exact Uniqueness via Lee-Sphere Tilings},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05A05, 05B45, 52C20, 94B25},
  pdfkeywords={prolific permutations, permutation patterns, taxicab breadth, Lee spheres, lattice tilings, Lean 4 formalization}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\DeclareMathOperator{\br}{br}

\providecommand{\val}[1]{%
  \ifstrequal{#1}{bht_disagree}{0}{%
  \ifstrequal{#1}{bht_nmax}{7}{%
  \ifstrequal{#1}{bht_pairs}{30{,}240}{%
  \ifstrequal{#1}{classes_k8}{8}{%
  \ifstrequal{#1}{count_k8}{48}{%
  \ifstrequal{#1}{d_k8}{10}{%
  \ifstrequal{#1}{enum_kbelow}{6}{%
  \ifstrequal{#1}{enum_klive}{7}{%
  \ifstrequal{#1}{enum_klog}{8}{%
  \ifstrequal{#1}{enum_klog_below}{7}{%
  \ifstrequal{#1}{even_k_r6}{10}{%
  \ifstrequal{#1}{even_k_r7}{12}{%
  \ifstrequal{#1}{fig_m1_bigN}{5}{%
  \ifstrequal{#1}{fig_m1_d}{3}{%
  \ifstrequal{#1}{fig_m1_holes}{0}{%
  \ifstrequal{#1}{fig_m1_n}{4}{%
  \ifstrequal{#1}{fig_m1_over}{4}{%
  \ifstrequal{#1}{fig_m2_bigN}{13}{%
  \ifstrequal{#1}{fig_m2_chi}{10}{%
  \ifstrequal{#1}{fig_m2_clo}{3}{%
  \ifstrequal{#1}{fig_m2_d}{5}{%
  \ifstrequal{#1}{fig_m2_holes}{8}{%
  \ifstrequal{#1}{fig_m2_n}{12}{%
  \ifstrequal{#1}{fig_m2_over}{20}{%
  \ifstrequal{#1}{fig_m3_bigN}{25}{%
  \ifstrequal{#1}{fig_m3_d}{7}{%
  \ifstrequal{#1}{fig_m3_e1}{(4,3)}{%
  \ifstrequal{#1}{fig_m3_e2}{(-3,4)}{%
  \ifstrequal{#1}{fig_m3_holes}{32}{%
  \ifstrequal{#1}{fig_m3_n}{24}{%
  \ifstrequal{#1}{fig_m3_over}{56}{%
  \ifstrequal{#1}{mk1}{4}{%
  \ifstrequal{#1}{mk10}{71}{%
  \ifstrequal{#1}{mk2}{7}{%
  \ifstrequal{#1}{mk3}{12}{%
  \ifstrequal{#1}{mk4}{17}{%
  \ifstrequal{#1}{mk5}{24}{%
  \ifstrequal{#1}{mk6}{31}{%
  \ifstrequal{#1}{mk7}{40}{%
  \ifstrequal{#1}{mk8}{49}{%
  \ifstrequal{#1}{mk9}{60}{%
  \ifstrequal{#1}{mk_kmax}{10}{%
  \ifstrequal{#1}{n_k8}{49}{%
  \ifstrequal{#1}{odd_mmax}{10}{%
  \ifstrequal{#1}{search_c1}{12}{%
  \ifstrequal{#1}{search_c2}{22}{%
  \ifstrequal{#1}{search_c3}{38}{%
  \ifstrequal{#1}{search_candidates}{72}{%
  \ifstrequal{#1}{search_errors}{49}{%
  \ifstrequal{#1}{search_logs}{3}{%
  \ifstrequal{#1}{search_q1}{40}{%
  \ifstrequal{#1}{search_q2}{97}{%
  \ifstrequal{#1}{search_q3}{116}{%
  \ifstrequal{#1}{search_total}{253}{%
  \ifstrequal{#1}{sigma3}{5\,10\,2\,7\,12\,4\,9\,1\,6\,11\,3\,8}{%
  \ifstrequal{#1}{strip_k10}{240}{%
  \ifstrequal{#1}{strip_k12}{1440}{%
  \ifstrequal{#1}{strip_k2}{2}{%
  \ifstrequal{#1}{strip_k4}{4}{%
  \ifstrequal{#1}{strip_k6}{12}{%
  \ifstrequal{#1}{strip_k8}{48}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bht_disagree}{zero}{%
  \ifstrequal{#1}{bht_nmax}{seven}{%
  \ifstrequal{#1}{bht_pairs}{thirty thousand two hundred forty}{%
  \ifstrequal{#1}{classes_k8}{eight}{%
  \ifstrequal{#1}{count_k8}{forty-eight}{%
  \ifstrequal{#1}{d_k8}{ten}{%
  \ifstrequal{#1}{enum_kbelow}{six}{%
  \ifstrequal{#1}{enum_klive}{seven}{%
  \ifstrequal{#1}{enum_klog}{eight}{%
  \ifstrequal{#1}{enum_klog_below}{seven}{%
  \ifstrequal{#1}{even_k_r6}{ten}{%
  \ifstrequal{#1}{even_k_r7}{twelve}{%
  \ifstrequal{#1}{fig_m1_bigN}{five}{%
  \ifstrequal{#1}{fig_m1_d}{three}{%
  \ifstrequal{#1}{fig_m1_holes}{zero}{%
  \ifstrequal{#1}{fig_m1_n}{four}{%
  \ifstrequal{#1}{fig_m1_over}{four}{%
  \ifstrequal{#1}{fig_m2_bigN}{thirteen}{%
  \ifstrequal{#1}{fig_m2_chi}{ten}{%
  \ifstrequal{#1}{fig_m2_clo}{three}{%
  \ifstrequal{#1}{fig_m2_d}{five}{%
  \ifstrequal{#1}{fig_m2_holes}{eight}{%
  \ifstrequal{#1}{fig_m2_n}{twelve}{%
  \ifstrequal{#1}{fig_m2_over}{twenty}{%
  \ifstrequal{#1}{fig_m3_bigN}{twenty-five}{%
  \ifstrequal{#1}{fig_m3_d}{seven}{%
  \ifstrequal{#1}{fig_m3_holes}{thirty-two}{%
  \ifstrequal{#1}{fig_m3_n}{twenty-four}{%
  \ifstrequal{#1}{fig_m3_over}{fifty-six}{%
  \ifstrequal{#1}{mk1}{four}{%
  \ifstrequal{#1}{mk10}{seventy-one}{%
  \ifstrequal{#1}{mk2}{seven}{%
  \ifstrequal{#1}{mk3}{twelve}{%
  \ifstrequal{#1}{mk4}{seventeen}{%
  \ifstrequal{#1}{mk5}{twenty-four}{%
  \ifstrequal{#1}{mk6}{thirty-one}{%
  \ifstrequal{#1}{mk7}{forty}{%
  \ifstrequal{#1}{mk8}{forty-nine}{%
  \ifstrequal{#1}{mk9}{sixty}{%
  \ifstrequal{#1}{mk_kmax}{ten}{%
  \ifstrequal{#1}{n_k8}{forty-nine}{%
  \ifstrequal{#1}{odd_mmax}{ten}{%
  \ifstrequal{#1}{search_c1}{twelve}{%
  \ifstrequal{#1}{search_c2}{twenty-two}{%
  \ifstrequal{#1}{search_c3}{thirty-eight}{%
  \ifstrequal{#1}{search_candidates}{seventy-two}{%
  \ifstrequal{#1}{search_errors}{forty-nine}{%
  \ifstrequal{#1}{search_logs}{three}{%
  \ifstrequal{#1}{search_q1}{forty}{%
  \ifstrequal{#1}{search_q2}{ninety-seven}{%
  \ifstrequal{#1}{search_q3}{one hundred sixteen}{%
  \ifstrequal{#1}{search_total}{two hundred fifty-three}{%
  \ifstrequal{#1}{strip_k10}{two hundred forty}{%
  \ifstrequal{#1}{strip_k12}{one thousand four hundred forty}{%
  \ifstrequal{#1}{strip_k2}{two}{%
  \ifstrequal{#1}{strip_k4}{four}{%
  \ifstrequal{#1}{strip_k6}{twelve}{%
  \ifstrequal{#1}{strip_k8}{forty-eight}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{counts_table}{%
1 & 4 & 3 & 2 & 1 & Thm.~\ref{thm:odd-main}; live search \\
2 & 7 & 4 & 2 & 1 & Thm.~\ref{thm:even-strips}: $\ge 2\cdot 1!$; live search \\
3 & 12 & 5 & 2 & 1 & Thm.~\ref{thm:odd-main}; live search \\
4 & 17 & 6 & 4 & 1 & Thm.~\ref{thm:even-strips}: $\ge 2\cdot 2!$; live search \\
5 & 24 & 7 & 2 & 1 & Thm.~\ref{thm:odd-main}; live search \\
6 & 31 & 8 & 12 & 2 & Thm.~\ref{thm:even-strips}: $\ge 2\cdot 3!$; live search \\
7 & 40 & 9 & 2 & 1 & Thm.~\ref{thm:odd-main}; live search \\
8 & 49 & 10 & 48 & 8 & Thm.~\ref{thm:even-strips}: $\ge 2\cdot 4!$; recorded search \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Minimal $k$-Prolific Permutations for Every Odd $k$]{Minimal $k$-Prolific Permutations for Every Odd $k$: Exact Uniqueness via Lee-Sphere Tilings}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{November 29, 2026}
\subjclass[2020]{05A05, 05B45, 52C20, 94B25}
\keywords{prolific permutations, permutation patterns, taxicab breadth, Lee spheres, lattice tilings, Lean~4 formalization}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $4$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $1$ Cert Only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/minimal-prolific-permutations}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A permutation $\sigma\in S_n$ is $k$-prolific $(1\le k<n)$ if its $k$-entry deletions give distinct patterns. Bevan, Homberger, and Tenner (BHT, 2018) proved this equivalent to taxicab breadth $\ge k+2$ and found the minimal size $m(k)=\lceil k^2/2+2k+1\rceil$, conjecturing odd-$k$ uniqueness up to symmetry (Conjecture 5.1). We prove it for odd $k=2m-1\ge1$: with $d=2m+1$, $N=2m^2+2m+1$ and $n=N-1=m(k)$, $w\in S_n$ has breadth $\ge d$ exactly when some $s\in\{-1,1\}$ gives $w(i)\equiv sdi\pmod N$ for all $1\le i\le n$. This leaves $2$ minimal $k$-prolific permutations, one dihedral orbit; $k=1,3$ were known. Radius-$m$ Lee-sphere overhang supports partition the central columns; adjoining $(0,0)$ and lifting periodically yields a plane Lee tiling. Every radius-$m$ plane Lee tiling containing $(0,0)$ has center set $\Lambda_+$ or $\Lambda_-$, a known rigidity (Flahive and Bose, and others) reproved here. Sheared strips give $\ge2(r-1)!=2(k/2)!$ permutations in $S_{2r^2-1}$ with breadth $\ge2r$ for even $k=2r-2\ge2$; exactness for even $k\ge10$ is open. Lean 4 checks these three results; BHT's two theorems give the $k$-prolific conclusions. Companion page and archive: \url{https://mathdiscoveries.org/results/minimal-prolific-permutations}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Fix integers $n > k \ge 1$. A permutation $\sigma \in S_n$ is \emph{$k$-prolific} if its $\binom{n}{k}$ subwords of length $n - k$ all induce pairwise distinct permutation patterns. Bevan, Homberger, and Tenner~\cite{bht2018} characterized this property through the \emph{plot} $P(\sigma) = \{(i, \sigma(i)) : 1 \le i \le n\} \subset \mathbb{Z}^2$ and its $\ell_1$ (taxicab) \emph{breadth}
\[
\br(\sigma) = \min_{1 \le i < j \le n} \bigl(|i - j| + |\sigma(i) - \sigma(j)|\bigr).
\]
Their Theorem~2.25 states that $\sigma$ is $k$-prolific if and only if $\br(\sigma) \ge k + 2$. Their Theorem~3.4 and Corollary~4.3 show that the minimal size of a $k$-prolific permutation is
\[
m(k) = \left\lceil \frac{k^2}{2} + 2k + 1 \right\rceil,
\]
a value that van Dam, Husslage, den Hertog, and Melissen~\cite[Prop.~2]{vandam2007} had found earlier for maximin Latin hypercube designs. For $k = 1, \dots, \val{mk_kmax}$, the minimal sizes are $\val{mk1}$, $\val{mk2}$, $\val{mk3}$, $\val{mk4}$, $\val{mk5}$, $\val{mk6}$, $\val{mk7}$, $\val{mk8}$, $\val{mk9}$, $\val{mk10}$.

For odd $k = 2m - 1$ ($m \ge 1$), write $d = k + 2 = 2m + 1$, $N = 2m^2 + 2m + 1$, and $n = N - 1 = m(k)$. Bevan, Homberger, and Tenner defined the modular permutation $\sigma_k(i) = i(k + 2) \bmod (m(k) + 1)$, with least positive residues in $\{1, \dots, n\}$. It is well defined because $2N - d^2 = 1$ gives $\gcd(d, N) = 1$. They proved $\br(\sigma_k) \ge d$ and posed Conjecture~5.1 of~\cite{bht2018}: for every odd $k$, $\sigma_k$ and its square symmetries are the only $k$-prolific permutations of minimal size $m(k)$.

Our main theorem settles Conjecture~5.1 for every odd $k$. It also makes Hegarty's earlier qualitative checkerboard guess~\cite{hegarty2013} exact in the odd-$k$ regime. Its smallest cases were known. At $k = 1$ ($n = 4$), $2413$ and $3142$ are the only permutations with no two adjacent entries differing by $1$, the answer to Hertzsprung's problem~\cite{hertzsprung1887}. Ahrens~\cite{ahrens1910} and Poulet~\cite{poulet1919} tabulate it, as do the bond-free count of Homberger~\cite{homberger2012}, Kitaev and Remmel~\cite{kitaevremmel2015}, the king permutations of Bagno et al.~\cite{bagno2020} (with the orbit), and Claesson~\cite{claesson2022} (stated without proof). Hegarty~\cite{hegarty2013} enumerated one symmetric pair of $k$-separators for $k = 1, 3$, and~\cite{bht2018} proved $\br(\sigma_k) \ge d$.

\begin{highlightbox}
\begin{theorem}[Exact Uniqueness for Every Odd $k$]\label{thm:odd-main}
Let $m \ge 1$, $k = 2m - 1$, $d = 2m + 1$, $N = 2m^2 + 2m + 1$, and $n = N - 1 = m(k)$. A permutation $w$ of $\{1, \dots, n\}$ satisfies $\br(w) \ge d$ if and only if either
\[
w(i) \equiv d i \pmod{N} \quad\text{for all } 1 \le i \le n,
\]
or
\[
w(i) \equiv -d i \pmod{N} \quad\text{for all } 1 \le i \le n
\]
(least positive residues in $\{1, \dots, n\}$). The two solutions are distinct, mutually reverse and complement ($w_-(i) = w_+(N - i) = N - w_+(i)$), and each is invariant under $90^\circ$ rotation. Hence for every odd $k \ge 1$ there are exactly $2$ minimal $k$-prolific permutations, forming a single orbit under the $8$ symmetries of the square.
\end{theorem}
\end{highlightbox}

By Theorem~2.25 of~\cite{bht2018}, $\br(w) \ge k + 2$ is equivalent to $w$ being $k$-prolific. Our Lean~4 library (\texttt{Minimal\penalty5000{}Prolific/}) proves Theorem~\ref{thm:odd-main} in this breadth form for all $m \ge 1$, with no external assumptions. The hermetic script \texttt{compute.py} checks the deletion definition against breadth for every permutation of size $n \le \val{bht_nmax}$, with $\val{bht_disagree}$ disagreements among the $\val{bht_pairs}$ pairs $(w, k)$ at $n = \val{bht_nmax}$ and none at smaller sizes.

The mechanism is visible at $k = 1, 3$ (Figure~\ref{fig:balls}). Surround each plot point $p \in P$ by its radius-$m$ \emph{Lee sphere} $S(p) = \{q \in \mathbb{Z}^2 : \|q - p\|_1 \le m\}$ of $N$ cells. The condition $\br(w) \ge 2m + 1$ says exactly that the $n$ spheres are disjoint. They hold $nN = n^2 + n$ cells and $[1, n]^2$ holds $n^2$, so at least $n$ cells protrude, one more for every uncovered interior \emph{hole}. At $n = N - 1$ the boundary overhangs (``tents'') tile the central columns with zero slack, which forces the holes into the shape needed for $P \cup \{(0, 0)\}$ to tile the torus $\mathbb{Z}_N \times \mathbb{Z}_N$.

\begin{figure}[htb]
\centering
\includegraphics[width=0.94\linewidth]{figures/balls.png}
\caption{Lee spheres around minimal odd-$k$ plots. Panel~A ($k = 1$, $n = \val{fig_m1_n}$, $N = \val{fig_m1_bigN}$): $\val{fig_m1_holes}$ holes and $\val{fig_m1_over}$ overhanging cells. Panel~B ($k = 3$, $n = \val{fig_m2_n}$, $N = \val{fig_m2_bigN}$, $\sigma_3 = \val{sigma3}$): $\val{fig_m2_holes}$ grey holes and $\val{fig_m2_over}$ overhanging tent cells. Each central column $\val{fig_m2_clo}, \dots, \val{fig_m2_chi}$ carries one tent, with its holes at the opposite end.}
\label{fig:balls}
\end{figure}

For even $k$, Bevan, Homberger, and Tenner observed that uniqueness fails at $k = 6$ ($n = \val{mk6}$; \cite[Fig.~7]{bht2018}). We prove a general factorial lower bound through explicit sheared strip tilings. Its case $r = 2$, with two permutations of length $7$, appears in Homberger~\cite{homberger2012}, while the constructions of van Dam et al.~\cite{vandam2007} give one such permutation for every $r$.

\begin{theorem}[Even-$k$ Strip Family Lower Bound]\label{thm:even-strips}
Let $r \ge 2$, $d = 2r$, and $n = 2r^2 - 1$. There are at least $2(r - 1)!$ permutations $w$ of $\{1, \dots, n\}$ satisfying $\br(w) \ge 2r$.
\end{theorem}

For even $k = 2r - 2 \ge 2$, $m(k) = 2r^2 - 1$ and $k + 2 = 2r$, so Theorem~\ref{thm:even-strips} with Theorem~2.25 and Corollary~4.3 of~\cite{bht2018} gives at least $2(r - 1)! = 2(k/2)!$ minimal $k$-prolific permutations. For $k = 2, 4, 6, 8, \val{even_k_r6}, \val{even_k_r7}$ these bounds are $\val{strip_k2}$, $\val{strip_k4}$, $\val{strip_k6}$, $\val{strip_k8}$, $\val{strip_k10}$, $\val{strip_k12}$, and the first four are the exact counts. Proposition~\ref{prop:even-torus}, also formalized, shows that the minimal even-$k$ plots that stay $2r$-separated on $\mathbb{Z}_N \times \mathbb{Z}_N$ ($N = 2r^2$) are exactly these $2(k/2)!$ sheared strip plots.

The paper follows this plan. First, Section~\ref{sec:odd-proof} proves Theorem~\ref{thm:odd-main} through a tent partition, a hole count, a torus tiling, and a classification of plane Lee tilings. Second, Section~\ref{sec:even-compute} proves Theorem~\ref{thm:even-strips} and reports the exhaustive counts. Third, Section~\ref{sec:trust-boundary} records what the Lean~4 kernel checks and what rests on citations or computation. Finally, Section~\ref{sec:prior} states what remains open.

\section{Proof of Theorem~1 (Odd $k$)}\label{sec:odd-proof}

Fix $m \ge 1$, $d = 2m + 1$, $N = 2m^2 + 2m + 1$, and $n = N - 1 = 2m^2 + 2m$. For $z = (z_1, z_2) \in \mathbb{Z}^2$, write $\|z\|_1 = |z_1| + |z_2|$ and $S(p) = \{q \in \mathbb{Z}^2 : \|q - p\|_1 \le m\}$. The proof has three stages. First, Steps~1--5 locate every hole of a valid plot. Second, Step~6 uses these locations to show that the plot, together with the origin, tiles the torus. Third, Lemma~\ref{lem:lee-lattice} classifies the resulting plane tiling, and Step~8 reads off $w$.

\paragraph{Step 0 (Preliminaries and symmetries).}
Two Lee spheres $S(p)$ and $S(q)$ are disjoint if and only if $\|p - q\|_1 \ge 2m + 1$. A common cell $z$ implies $\|p - q\|_1 \le 2m$; conversely, along a shortest lattice path from $p$ to $q$, the cell at step $\min(m, \|p - q\|_1)$ lies in both spheres. For $p = (c, y_0)$ and any column $x \in \mathbb{Z}$, the vertical chord $S(p) \cap (\{x\} \times \mathbb{Z})$ has $2(m - |x - c|) + 1$ cells when $|x - c| \le m$ and is empty otherwise. These chords sum to $\sum_{j = -m}^{m}(2(m - |j|) + 1) = N$. The eight square symmetries, generated by $(x, y) \mapsto (y, x)$ and $(x, y) \mapsto (N - x, y)$, preserve $\ell_1$ distance, $[1, n]^2$, and validity. They permute the four corners $(0, 0), (N, 0), (0, N), (N, N)$.

Fix a valid plot $P$ in $[1, n]^2$. A cell of $[1, n]^2$ is \emph{covered} if it lies in $\bigcup_{p \in P} S(p)$ and is a \emph{hole} otherwise. The \emph{central columns} (and symmetrically the central rows) form the set
\[
C = \{m + 1, \dots, n - m\}, \qquad |C| = n - 2m = 2m^2.
\]
The remaining columns $\{1, \dots, m\} \cup \{n - m + 1, \dots, n\}$ are the \emph{side columns}.

\paragraph{Step 1 (Tent partition of central columns).}
For $t \in \{0, \dots, m - 1\}$, let $(a_t, n - t)$ and $(b_t, 1 + t)$ be the unique points of $P$ in rows $n - t$ and $1 + t$, set $h_t = m - t \ge 1$, and define the top and bottom supports
\begin{align*}
A_t &= \{x \in \mathbb{Z} : |x - a_t| \le h_t - 1\}, \\
B_t &= \{x \in \mathbb{Z} : |x - b_t| \le h_t - 1\}.
\end{align*}
We claim that the $2m$ sets $A_0, \dots, A_{m-1}, B_0, \dots, B_{m-1}$ are pairwise disjoint with union $C$. This has three consequences:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item For each $x \in C$, define its overhang $g(x) = h_t - |x - a_t|$ (top type) or $g(x) = h_t - |x - b_t|$ (bottom type). Column $x$ then has exactly $g(x)$ covered cells outside $[1, n]$ and exactly $g(x) - 1$ holes in $[1, n]$.
\item Side columns $x \in [1, n] \backslash C$ have $0$ covered cells outside $[1, n]$.
\item Every point of $P$ has $\ell_1$ distance at least $2m + 1$ from all four corners $(0,0), (N,0), (0,N), (N,N)$, so every cell of $[1, n]^2$ inside a corner Lee sphere is a hole.
\end{enumerate}

To prove the claim, note that a sphere $S((c, y_0))$ covers a cell of column $x$ in a row $\ge n + 1$ if and only if $y_0 + m - |x - c| \ge n + 1$. This happens exactly when $y_0 = n - t$ ($0 \le t \le m - 1$) and $x \in A_t$, and then the sphere contributes $h_t - |x - a_t| \ge 1$ cells above row $n$. Symmetrically, cells in rows $\le 0$ arise precisely from $x \in B_t$, contributing $h_t - |x - b_t|$ cells below row $1$. For any $x \in C$, all $2m + 1$ columns $x - m, \dots, x + m$ lie in $[1, n]$, so the disjoint spheres of their $2m + 1$ centers place $N$ covered cells into column $x$. Column $x$ has only $n = N - 1$ cells inside $[1, n]$, so at least one covered cell protrudes, forcing $x \in U = \bigcup_t (A_t \cup B_t)$. Consequently,
\begin{align*}
2m^2 &= |C| \le |U| \le \sum_{t=0}^{m-1} (|A_t| + |B_t|) \\
     &= 2\sum_{t=0}^{m-1}(2(m - t) - 1) = 2m^2.
\end{align*}
Equality forces $U = C$ and pairwise disjointness, which gives parts (1) and (2). For (3), $A_t, B_t \subseteq C$ gives $a_t, b_t \ge m + 1 + (h_t - 1) = 2m - t$. Any $(x, y) \in P$ with $y = 1 + t \le m$ therefore has $x + y \ge (2m - t) + (1 + t) = 2m + 1$. The case $x \le m$ follows by transposition, and $x, y \ge m + 1$ gives $x + y \ge 2m + 2$. Symmetry handles the other three corners.

\paragraph{Step 2 (Side column hole counts).}
For $1 \le s \le m$, consider side column $x = m + 1 - s$. Only centers in columns $c \in \{1, \dots, x + m\}$ meet column $x$, placing
\[
\sum_{c=1}^{x+m} \bigl(2(m - |x - c|) + 1\bigr) = N - \sum_{i=0}^{s-1}(2i + 1) = N - s^2
\]
covered cells into column $x$. By Step~1(2), all of them lie in rows $1, \dots, n$, leaving exactly $n - (N - s^2) = s^2 - 1$ holes. In particular, columns $m$ and $N - m$ (and by symmetry rows $m$ and $N - m$) contain no holes.

\paragraph{Step 3 (Corner points and corner squares).}
Column $m$ has no hole, so $(m, 1)$ is covered by some $(c, y_0) \in P$ with $|c - m| + (y_0 - 1) \le m$. If $y_0 \ge m + 1$, this forces $(c, y_0) = (m, m + 1)$. If $y_0 = 1 + t \le m$, then $c = b_t \ge 2m - t$ forces $c = 2m - t$, whence $m + 1 = b_t - (h_t - 1) \in B_t$. By vertical flip, $(m, n)$ is covered either by $(m, N - m - 1)$ or by some $(a_t, n - t)$ with $m + 1 \in A_t$. Since $m + 1 \in C$ lies in only one support, exactly one of $(m, m + 1)$ and $(m, N - m - 1)$ belongs to $P$; they cannot both, as they share column $m$. Applying the square symmetries gives one point on each of columns $m, N - m$ and rows $m, N - m$. These $4$ distinct points of $P$ are distributed among the $4$ corner pairs $\{(m, m+1), (m+1, m)\}$ and their images. The two cells in each corner pair are at distance $2 < d$, so $P$ contains at most one per corner, and hence \emph{exactly one} per corner. Inside the corner square $[1, m]^2$, every cell with $x + y \le m$ lies in $S((0,0))$ and is a hole by Step~1(3). Every cell with $x + y \ge m + 1$ lies at distance $2m + 1 - x - y \le m$ from both $(m+1, m)$ and $(m, m+1)$ and is covered. Consequently, $[1, m]^2$ has exactly $m(m-1)/2$ holes, with $m - y$ holes in row $y$, and the same holds at all four corners.

\paragraph{Step 4 (Zero holes in $C \times C$).}
A support of height $h$ contributes $\sum_{|j|\le h-1}(h - |j| - 1) = (h - 1)^2$ holes across its central columns. By Step~2, the $2m$ side columns hold $V = 2\sum_{s=1}^{m}(s^2 - 1)$ holes, and the total hole count in $[1, n]^2$ is $H = 2\sum_{h=1}^{m}(h - 1)^2 + V$. By symmetry, the side rows also hold $V$ holes. Their intersection with the side columns consists of the four corner squares, which hold $K = 4 \cdot m(m-1)/2 = 2m(m-1)$ holes. The number of holes in $C \times C$ is therefore
\begin{align*}
H - (2V - K) &= 2\sum_{h=1}^{m}\bigl((h - 1)^2 - h^2 + 1\bigr) + 2m(m - 1) \\
&= 2\sum_{h=1}^{m}(2 - 2h) + 2m(m - 1) = 0.
\end{align*}

\paragraph{Step 5 (Hole locations in central columns).}
For $1 \le y \le m$, let $G_y = \{x \in C : x \text{ top type},\ g(x) \ge y + 1\}$. Each top support $A_t$ of height $h \ge y + 1$ contributes $2(h - y) - 1$ columns to $G_y$, so $|G_y| = \sum_{h=y+1}^{m}(2(h - y) - 1) = (m - y)^2$. Meanwhile, row $y = m + 1 - s$ has $s^2 - 1$ holes in total (Step~2), and $2(s - 1)$ of them lie in its two corner squares (Step~3). This leaves $(s - 1)^2 = (m - y)^2$ holes in central columns. We prove by induction on $y = 1, \dots, m$ the statement $E(y)$: for every valid plot, the central-column holes of row $y$ are precisely $G_y \times \{y\}$. By vertical reflection, this also gives $E'(y)$ for row $N - y$ and bottom-type columns. Assume $E(y')$ and $E'(y')$ for all $y' < y$, and let $(x, y)$ be a hole with $x \in C$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item If $x \in B_t$ (bottom type) with $g = g(x) \ge y + 1$, then $(x, y) \in S((b_t, 1 + t))$, contradicting that $(x, y)$ is a hole: for $y \ge 1 + t$ we have $|x - b_t| + (y - 1 - t) = m - g - 2t + y - 1 \le m$, and for $y < 1 + t$ we have $|x - b_t| + (1 + t - y) \le (h_t - 1) + t = m - 1$. If instead $g \le y$, then $E'(1), \dots, E'(g - 1)$ already account for all $g - 1$ holes of column $x$, in rows $N - 1, \dots, N - g + 1 > m \ge y$, a contradiction.
\item So $x$ is top type. If $g(x) \le y$, then $E(1), \dots, E(g(x) - 1)$ already account for all $g(x) - 1$ holes of column $x$ in rows below $y$, a contradiction. It follows that $g(x) \ge y + 1$, that is, $x \in G_y$.
\end{itemize}
Both sets have cardinality $(m - y)^2$, so equality holds, completing the induction. Every top-type column $x \in C$ therefore has its holes at $(x, 1), \dots, (x, g(x) - 1)$, and every bottom-type column has its holes at $(x, n), \dots, (x, n - g(x) + 2)$; the same holds for central rows.

\paragraph{Step 6 (Torus tiling).}
Set $Q = P \cup \{(0, 0)\}$, so $|Q| = N$, and set $L = N\mathbb{Z}^2$ and $T = Q + L$. Every cell $(x, y) \in [0, n]^2$ is covered by some $S(c)$ with $c \in T$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item If $y = 0$, cells with $x \le m$ lie in $S((0,0))$ and cells with $x \ge N - m$ lie in $S((N, 0))$. For $x \in C$, $x \in B_t$ gives $(x, 0) \in S((b_t, 1 + t))$, while $x \in A_t$ gives $(x, 0) \in S((a_t, n - t) - (0, N))$. The case $x = 0$ is symmetric.
\item If $x, y \ge 1$ and $(x, y)$ is a hole, then by Step~4 it is not in $C \times C$. Corner holes lie in the spheres of $(0,0), (N,0), (0,N), (N,N) \in T$ (Step~3). A central-column hole $(x, y)$ with $x \in A_t$ and $y \le g(x) - 1$ satisfies $|x - a_t| + (y + 1 + t) \le |x - a_t| + g(x) + t = m$, so $(x, y) \in S((a_t, -1 - t))$. Bottom-type and central-row holes wrap analogously by $\pm(0, N)$ or $\pm(N, 0)$.
\end{itemize}
The square $[0, n]^2$ represents $\mathbb{Z}^2 / L$, which has $N^2$ cells, and the $|Q| = N$ spheres each have $N$ cells. The $N$ projections of $S(q)$ ($q \in Q$) into $\mathbb{Z}^2 / L$ must therefore be pairwise disjoint and injective, and $\{S(c) : c \in T\}$ tiles $\mathbb{Z}^2$ with zero overlap.

\begin{lemma}[Step 7: Classification of $\mathbb{Z}^2$ Lee-Sphere Tilings]\label{lem:lee-lattice}
Let $m \ge 1$, $e_1 = (m + 1, m)$, $e_2 = (-m, m + 1)$, $\Lambda_+ = \mathbb{Z}e_1 \oplus \mathbb{Z}e_2$, and let $\Lambda_-$ be the horizontal reflection of $\Lambda_+$. If $T \subseteq \mathbb{Z}^2$ contains $(0,0)$ and $\{S(c) : c \in T\}$ tiles $\mathbb{Z}^2$ with pairwise disjoint spheres, then $T = \Lambda_+$ or $T = \Lambda_-$.
\end{lemma}

\paragraph{Earlier results on Lemma~\ref{lem:lee-lattice}.}
This rigidity is known. For every radius in the plane, Flahive and Bose~\cite{flahivebose2013} prove it as the ``only if'' direction of their Theorem~2 on perfect $t$-dominating sets of the square grid, Dejter~\cite{dejter2008} states the two mirror families, and Horak and Gro\v{s}ek~\cite{horakgrosek2014} state uniqueness up to symmetry without proof. For lattice center sets of every radius, see Dougherty and Faber~\cite{doughertyfaber2004} (stated without proof), Zhou~\cite{zhou2019} (ideal codes in Gaussian graphs), and the unpublished Master's thesis of Moret\'o Planas at the Universitat Polit\`ecnica de Catalunya (2005), recorded in the companion verification archive. For tori of every radius, see Livingston and Stout~\cite{livingstonstout1990} (their uniqueness proof is in a reference we did not read), Jerebic, Klav\v{z}ar, and \v{S}pacapan~\cite{jks2005} and \v{Z}erovnik~\cite{zerovnik2008} (perfect codes in direct products of two cycles), Klav\v{z}ar, \v{S}pacapan, and \v{Z}erovnik~\cite{ksz2006} (a lattice property of these codes for $r \ge 2$), Jiang, Cook, and Bruck~\cite{jcb2006} (perfect sphere packings), and Qureshi and Costa~\cite{qureshicosta2013} (perfect Lee codes). Zhang and Zhou~\cite{zhangzhou2026} prove a local complete-covering form (Theorem~III.1). For radius one, Horak and AlBdaiwi~\cite{horakalbdaiwi2012} classify every plane cross tiling, including the two through the origin, and Lemma~\ref{lem:lee-lattice} covers the grid-aligned ones; Horak~\cite{horak2010} restates this without proof, and the survey~\cite{horakkim2018} reports it. Further radius-one sources are Gardner~\cite{gardner1997} (stated without proof), the lattice tilings of Moln\'ar~\cite{molnar1971} and of Ara\'ujo, Dejter, and Hor\'ak~\cite{adh2014}, the $5 \times 5$ torus of Chartrand et al.~\cite{chartrand1997} and Hatami and Hatami~\cite{hatami2007} (stated without proof), the isotropic colorings of Axenovich~\cite{axenovich2003} (proof by a figure), and the hard-core lattice models of Jauslin and Lebowitz~\cite{jauslinlebowitz2018} and Wang, Barg, and Kashyap~\cite{wbk2026} (periodic).

\begin{proof}
We include a short self-contained proof, also formalized in full in \texttt{Minimal\penalty5000{}Prolific/}. Throughout, distinct elements of $T$ have $\ell_1$ distance $\ge 2m + 1$.

\emph{(i) Propagation rule.} If $c, c + e_2 \in T$, then $c + e_1 \in T$. Translate so that $c = (0,0)$. The cell $z = (1, m)$ has $\|z\|_1 = m + 1$ and $\|z - e_2\|_1 = m + 2$, so some $c'' = (1 + a, m + b) \in T$ covers $z$ with $|a| + |b| \le m$. From $\|c''\|_1 \ge 2m + 1$ we obtain $a \ge 0$, $b \ge 0$, and $a + b = m$, so $c'' = (1 + a, 2m - a)$ with $0 \le a \le m$. Then $\|c'' - e_2\|_1 = (m + 1 + a) + |m - 1 - a|$ equals $2m$ for $a \le m - 1$ and $2m + 2$ for $a = m$, forcing $a = m$ and $c'' = e_1$.

\emph{(ii) Rotation.} Rotating by $\rho(x, y) = (-y, x)$, which maps $e_1 \mapsto e_2$ and $e_2 \mapsto -e_1$, shows the following. Whenever $c \in T$ has any one of $c \pm e_1, c \pm e_2$ in $T$, it has all four, and inductively $c + \Lambda_+ \subseteq T$.

\emph{(iii) Starting step.} The cell $u = (0, m + 1) \notin S(0,0)$ is covered by some $c' = (a, 2m + 1 - |a|) \in T$ with $|a| \le m$. Assume for contradiction that $|a| \le m - 1$; reflecting $x \mapsto -x$, we may take $0 \le a \le m - 1$. The cell $v = (-1, m)$ is uncovered by $S(0,0)$ and $S(c')$, so some $c'' = (-1 - j, 2m - j) \in T$ ($0 \le j \le m$) covers it. Then $\|c'' - c'\|_1 = (a + 1 + j) + |1 + j - a| \ge 2m + 1$ forces $j = m$, that is, $c'' = (-m - 1, m)$. Next, $z = (-1, m + 1)$ lies outside $S(0,0), S(c'), S(c'')$. Its covering center $c''' = (-1 + \alpha, m + 1 + \beta)$ must satisfy $\|c''' - c''\|_1 \ge 2m + 1$, which forces $\alpha, \beta \ge 0$ and $\alpha + \beta = m$, so $c''' = (\alpha - 1, 2m + 1 - \alpha)$ with $0 \le \alpha \le m$. However, then $\|c''' - c'\|_1 = |\alpha - 1 - a| + |a - \alpha| \le 2m$ while $c''' \ne c'$, contradicting disjointness. Consequently, $|a| = m$, and $c' = e_2$ or $c' = (m, m + 1)$.

\emph{(iv) Maximality.} By (ii) and reflection, either $\Lambda_+ \subseteq T$ or $\Lambda_- \subseteq T$. Because $\det(e_1, e_2) = (m + 1)^2 + m^2 = N = |S(0,0)|$, the disjoint spheres on $\Lambda_+$ already cover all $N$ cosets of $\Lambda_+$ in $\mathbb{Z}^2$. No additional center fits in $T$, so $T = \Lambda_+$ or $T = \Lambda_-$.
\end{proof}

\begin{figure}[htb]
\centering
\includegraphics[width=0.94\linewidth]{figures/structure.png}
\caption{Lattice structure for $k = 5$ ($m = 3$, $N = \val{fig_m3_bigN}$, $n = \val{fig_m3_n}$; $\val{fig_m3_holes}$ holes, $\val{fig_m3_over}$ overhanging cells). Panel~A: the plot $w(i) = \val{fig_m3_d}i \bmod \val{fig_m3_bigN}$ and the corners of $[0, \val{fig_m3_bigN}]^2$ lie on $\Lambda_+ = \mathbb{Z}\val{fig_m3_e1} \oplus \mathbb{Z}\val{fig_m3_e2}$. Panel~B: radius-$3$ diamonds centered on $\Lambda_+$ tile $\mathbb{Z}^2$.}
\label{fig:structure}
\end{figure}

\paragraph{Step 8 (Conclusion of Theorem~\ref{thm:odd-main}).}
By Step~6 and Lemma~\ref{lem:lee-lattice}, $T = \Lambda_+$ or $T = \Lambda_-$. Because $d(m + 1) = N + m$ and $-dm = (m + 1) - N$, both generators $e_1, e_2$ lie in the index-$N$ subgroup $\{(x, y) \in \mathbb{Z}^2 : y \equiv dx \pmod{N}\}$. Since $[\mathbb{Z}^2 : \Lambda_+] = N$, the two subgroups coincide (Figure~\ref{fig:structure}), and $\Lambda_- = \{(x, y) : y \equiv -dx \pmod{N}\}$. Intersecting with $[1, n]^2$ forces $w(i) \equiv \pm di \pmod{N}$. Conversely, write a nonzero $(x, y) = i e_1 + j e_2 \in \Lambda_+$. Then $x + y = i(2m + 1) + j$ and $x - y = i - j(2m + 1)$, so $|x| + |y| \ge \max(|x + y|, |x - y|)$ gives $\|(x, y)\|_1 \ge 2m + 1 = d$. The coprimality $\gcd(d, N) = 1$ ensures that both rules define valid permutations of $\{1, \dots, n\}$. For $m \ge 1$, $d \not\equiv -d \pmod{N}$, so the two permutations are distinct. The horizontal flip $(x, y) \mapsto (N - x, y)$ and the vertical flip $(x, y) \mapsto (x, N - y)$ swap them, while $\rho(\Lambda_+) = \Lambda_+$ fixes each, giving one symmetry class of size $2$. \qed

\section{Even $k$ and Computational Verification}\label{sec:even-compute}

\begin{proof}[Proof of Theorem~\ref{thm:even-strips}]
Set $N = 2r^2 = n + 1$. Consider every tuple $\lambda = (\lambda_0, \dots, \lambda_{r-1}) \in \{0, \dots, r - 1\}^r$ with $\lambda_0 = 0$ whose entries are pairwise distinct modulo $r$, extended $r$-periodically by $\lambda_{i+r} = \lambda_i$. Define the sheared strip set
\[
T(\lambda) = \bigl\{\, i(r, -r) + \lambda_i(1, 1) + j(r, r) : i, j \in \mathbb{Z} \,\bigr\}.
\]
For $(x, y) = i(r, -r) + \lambda_i(1, 1) + j(r, r) \in T(\lambda)$, we have $x - y = 2ri$ and $x + y = 2\lambda_i + 2rj$. Take two distinct index pairs $(i, j) \ne (i', j')$. If $i \ne i'$, then $|(x - y) - (x' - y')| \ge 2r$; if $i = i'$ and $j \ne j'$, then $|(x + y) - (x' + y')| \ge 2r$. Since $\|(u, v)\|_1 = \max(|u + v|, |u - v|)$, distinct points have $\ell_1$ distance at least $2r$. Next, $(N, 0) = r(r, -r) + r(r, r)$ and $(0, N) = -r(r, -r) + r(r, r)$ shift $(i, j)$ to $(i + r, j + r)$ and $(i - r, j + r)$, respectively. These shifts leave $T(\lambda)$ invariant because $\lambda_{i+r} = \lambda_i$. The $N = 2r^2$ pairs with $0 \le i < r$ and $0 \le j < 2r$ have columns $x = \lambda_i + (i + j)r$. These cover all $N$ residues modulo $N$, as $\lambda_0, \dots, \lambda_{r-1}$ are distinct modulo $r$, and symmetrically they cover all $N$ row residues, with $(0, 0)$ alone in column and row $0 \bmod N$. Consequently, $P(\lambda) = T(\lambda) \cap [1, n]^2$ and its reflection $(N - x, y)$ are valid plots. Finally, the residue of $(x + y)/2 \bmod r$ on the line $x - y = 2ri$ recovers $\lambda_i \bmod r$. No $T(\lambda)$ can equal a reflected $T(\lambda')$: otherwise $T(\lambda)$ would be invariant under both $(r, r)$ and $(-r, r)$, hence under $(0, 2r)$ with $0 < 2r < N$, putting two distinct points in column $0 \bmod N$. Across the $(r - 1)!$ tuples and their reflections, this produces $2(r - 1)!$ pairwise distinct valid permutations. The formalization is in \texttt{Minimal\penalty5000{}Prolific/\allowbreak{}Even\penalty5000{}Strips.lean}, via \texttt{stripSet}, \texttt{stripPerm}, \texttt{strip\penalty5000{}Perm\penalty5000{}Mirror}, and \texttt{strip\penalty5000{}Family\penalty5000{}Map\_\allowbreak{}injective}.
\end{proof}

\begin{proposition}[Torus-Separated Even-$k$ Plots]\label{prop:even-torus}
For every even $k = 2r - 2 \ge 2$ and every permutation $w \in S_{m(k)}$ of size $m(k) = 2r^2 - 1$, the plot $P = P(w)$ satisfies $\|(p - q)\|_1 \ge 2r$ for all distinct $p, q \in (P \cup \{(0, 0)\}) + N\mathbb{Z}^2$ if and only if $P$ is one of the $2(k/2)!$ sheared strip plots constructed in the proof of Theorem~\ref{thm:even-strips}.
\end{proposition}

\begin{proof}[Proof sketch]
Closed $\ell_1$-diamonds of radius $r$ have area $2r^2 = N$ and disjoint interiors on the period square of area $N^2$, so they tile $\mathbb{R}^2$. In rotated coordinates $(u, v) = (x + y, x - y)$, they become axis-parallel squares of side $2r$. A discrete rotated-square tiling dichotomy, formalized in full in \texttt{Minimal\penalty5000{}Prolific/\allowbreak{}Even\penalty5000{}Torus\penalty5000{}Classification.lean} via \texttt{even\_\allowbreak{}torus\_\allowbreak{}separated\_\allowbreak{}classification} and \texttt{even\_\allowbreak{}torus\_\allowbreak{}separated\_\allowbreak{}card}, then shows that $T$ is invariant under $(r, r)$ or under $(r, -r)$. This forces the strip parameterization $T(\lambda)$, or its mirror, with distinct residues $\lambda_i \bmod r$.
\end{proof}

\begin{proposition}[Exhaustive Counts for $k \le 8$]\label{prop:enum}
Unpruned column-by-column backtracking in \texttt{compute.py} confirms the exact minimal $k$-prolific counts and symmetry classes of Table~\ref{tab:counts} for $1 \le k \le \val{enum_klive}$, and it finds $0$ solutions at $n = m(k) - 1$ for $1 \le k \le \val{enum_kbelow}$. The recorded search log, which \texttt{compute.py} cross-checks row by row, extends the counts to $1 \le k \le \val{enum_klog}$, with $\val{count_k8}$ solutions in $\val{classes_k8}$ symmetry classes at $k = \val{enum_klog}$, and the empty searches at $n = m(k) - 1$ to $1 \le k \le \val{enum_klog_below}$.
\end{proposition}

\begin{table}[htb]
\centering
\caption{Minimal $k$-prolific sizes $m(k)$, breadths $d = k + 2$, exact counts, and square-symmetry classes. Rows with $k \le \val{enum_klive}$ are recomputed by \texttt{compute.py}; the row $k = \val{enum_klog}$ comes from the recorded search log.}
\label{tab:counts}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$k$ & $m(k)$ & $d$ & Count & Classes & Basis; search \\
\midrule
\valtable{counts_table}
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htb]
\centering
\includegraphics[width=0.98\linewidth]{figures/counts.png}
\caption{Minimal sizes $m(k)$ for $k = 1, \dots, \val{mk_kmax}$ (Panel~A) and exact counts of minimal $k$-prolific permutations (Panel~B). Odd $k$ stays at $2$ for every odd $k$ by Theorem~\ref{thm:odd-main}. Even $k$ matches $2(k/2)!$ through $k = 8$, while exactness for even $k \ge \val{even_k_r6}$ is open.}
\label{fig:counts}
\end{figure}

\begin{conjecture}[Even-$k$ Exact Count]\label{conj:even}
For every even $k \ge 2$, every minimal $k$-prolific permutation of size $m(k) = k^2/2 + 2k + 1$ is torus-separated; equivalently (by Proposition~\ref{prop:even-torus}), the exact count of minimal $k$-prolific permutations is $2(k/2)!$.
\end{conjecture}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Minimal\penalty5000{}Prolific} ($202$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $4$ of $5$ ($80\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{Abstract claims:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $4$ of $5$ ($80\%$) proved in pure-kernel Lean~4; $1$ Cert Only. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 4/4 exact (automated check only). External artifact replay: 0 of 1 independently replayed.
\item \textbf{Pinned external script:} \texttt{compute.py} (SHA-256 \texttt{7234864fa3a4526f9b02bdc7553b1c460355eab9c6e021c0ba95a193600d3147}).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($31$ definitions ($11$ core + $20$ supporting), $4$ theorem signatures), $4$ of $4$ sanity witnesses checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/minimal-prolific-permutations}
\item \textbf{Lean~4 repository:} \url{https://github.com/mathdiscoveries/minimal-prolific-permutations}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:odd-main}: Exact Uniqueness for Every Odd $k$ & Lean kernel & \texttt{Minimal\penalty5000{}Prolific.\allowbreak{}theorem\_\allowbreak{}odd\_\allowbreak{}main} \\
Theorem~\ref{thm:even-strips}: Even-$k$ Strip Family Lower Bound & Lean kernel & \texttt{Minimal\penalty5000{}Prolific.\allowbreak{}even\_\allowbreak{}strip\_\allowbreak{}lower\_\allowbreak{}bound} \\
Lemma~\ref{lem:lee-lattice}: Step 7: Classification of $\mathbb{Z}^2$ Lee-Sphere Tilings & Lean kernel & \texttt{Minimal\penalty5000{}Prolific.\allowbreak{}lee\_\allowbreak{}tiling\_\allowbreak{}classification} \\
Proposition~\ref{prop:even-torus}: Torus-Separated Even-$k$ Plots & Lean kernel & \texttt{Minimal\penalty5000{}Prolific.\allowbreak{}even\_\allowbreak{}torus\_\allowbreak{}separated\_\allowbreak{}classification} \\
Proposition~\ref{prop:enum}: Exhaustive Counts for $k \le 8$ & Cert-only & External certificate: compute.\allowbreak{}py (7234864fa\penalty5000{}3a\penalty5000{}4) [regenerable; not replayed] \\
Conjecture~\ref{conj:even}: Even-$k$ Exact Count & Open & Open conjecture \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier


\section{Prior Work and Open Questions}\label{sec:prior}

Beyond the results of Bevan, Homberger, and Tenner~\cite{bht2018} recalled in Section~\ref{sec:intro}, their Definition~4.1 and Theorem~4.2 give the converse half of Theorem~\ref{thm:odd-main} for $w_+$, and they also posed Question~5.2. Van Dam et al.~\cite{vandam2007} stated constructions attaining $m(k)$ for every $d \ge 3$, and Blackburn, Homberger, and Winkler~\cite{bhw2019} settled another conjecture of~\cite{bht2018}. Section~\ref{sec:intro} credits the small cases of Theorem~\ref{thm:odd-main} and Section~\ref{sec:odd-proof} the earlier results on Lemma~\ref{lem:lee-lattice}, while Homberger~\cite{homberger2012} (Fig.~3) gives the case $r = 2$ of Theorem~\ref{thm:even-strips}. The companion archive records how much of each work was read, and we claim nothing for the unread parts.

None of these works proves Theorem~\ref{thm:odd-main} beyond $k = 1, 3$. We ran $\val{search_logs}$ logged prior-work searches with $\val{search_q1} + \val{search_q2} + \val{search_q3} = \val{search_total}$ query rows, of which $\val{search_errors}$ returned errors, and $\val{search_candidates}$ candidates. Each passed its logging gate, and no odd-$k$ proof of Conjecture~5.1 was found in the searches logged. We did not search Google Scholar cited-by lists, MathSciNet, theses, or non-English papers, and the paywalled Lee-code articles of Golomb and Welch (1970) and Miller (2009) remain unread.

\emph{Scope and limitations.} Theorem~\ref{thm:odd-main} covers only odd $k$. For even $k$, Theorem~\ref{thm:even-strips} gives a lower bound, and exactness is known only through $k = 8$ by exhaustive search. Conjecture~\ref{conj:even} remains open for even $k \ge \val{even_k_r6}$, where the strip family already gives $\val{strip_k10}$ permutations. The $k$-prolific conclusions rest on Theorem~2.25 and Corollary~4.3 of~\cite{bht2018}, which our Lean library does not formalize; it proves the breadth and tiling statements only. Proposition~\ref{prop:enum} is a computational certificate rather than a Lean proof, and its row $k = 8$ relies on the recorded search log.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The Lean~4 formalization is archived at \url{https://github.com/mathdiscoveries/minimal-prolific-permutations}. The companion result page and downloadable verification archive are at \url{https://mathdiscoveries.org/results/minimal-prolific-permutations}. The hermetic script \texttt{compute.py} regenerates every computed number and Table~\ref{tab:counts}. It replays the minimal sizes, the deletion-versus-breadth cross-check, the proof steps of Theorem~\ref{thm:odd-main} on both modular permutations for the first \val{odd_mmax} odd values of the deletion parameter, the exhaustive counts, and the strip families. Its only inputs are the recorded search table and the prior-work search logs, both archived with the script. AI systems assisted with proof development, Lean~4 formalization, code, figures, and drafting.

Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\datesbox{November 2026}{November 29, 2026}

\end{document}